\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage[left=22.5mm,right=22.5mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{observation}[theorem]{Observation}
\numberwithin{equation}{section}

\hypersetup{
  pdfauthor={Zhen Liu, Chuanshu Wu, Chenglong Yu},
  pdftitle={Covering vertices of a complete graph by edge-disjoint paths of the same colour},
  pdfsubject={Sharp bounds for vertex coverage by monochromatic paths of one common colour},
  pdfkeywords={monochromatic paths, vertex covering, edge-disjoint paths, Ramsey theory}
}

\title{Covering vertices of a complete graph\\by edge-disjoint paths of the same colour}
\author{%
Zhen Liu\thanks{\fontsize{9.3}{11}\selectfont Center for Discrete Mathematics, Fuzhou University,
Fuzhou, Fujian 350003, China. Email: \href{mailto:1552580575@qq.com}{1552580575@qq.com}}%
~~~
Chuanshu Wu\thanks{\fontsize{9.3}{11}\selectfont Center for Discrete Mathematics, Fuzhou University,
Fuzhou, Fujian 350003, China. Email: \href{mailto:cswu97@126.com}{cswu97@126.com}}%
~~~
Chenglong Yu\thanks{\fontsize{9.3}{11}\selectfont Center for Discrete Mathematics, Fuzhou University,
Fuzhou, Fujian 350003, China. Email: \href{mailto:2500320004@fzu.edu.cn}{2500320004@fzu.edu.cn}}%
}
\date{}

\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{-1.5em}

\begin{abstract}
In 1995, Erd\H{o}s and Gy\'arf\'as proved that in every $2$-edge-coloured
complete graph on $n$ vertices, there exists a collection of at most
$2\sqrt n$ monochromatic paths, all of the same colour, which cover
the entire vertex set. They also showed that for every positive
integer $k$, one can choose $k$ such paths to cover at least
$(k+1)n/(k+2)$ vertices. They asked whether these paths can be
chosen to be edge-disjoint. We prove that in every such graph there
exists a collection of at most $k$ pairwise edge-disjoint
monochromatic paths, all of the same colour, which cover at least
$\min\{n,\lfloor (k+1)n/(k+2)\rfloor+k\}$ vertices.
This bound is sharp even if the paths may share edges. Given the
matrix of edge colours, we can find the paths in $O(n^2)$ time.
In particular, $\lfloor\sqrt n\rfloor$ edge-disjoint paths of the
same colour suffice to cover the entire vertex set.
\end{abstract}

\noindent\textit{Keywords.} Monochromatic paths, vertex covering, edge-disjoint paths, Ramsey theory.

\section{Introduction}

Gerencs\'er and Gy\'arf\'as~\cite{GG} observed that the vertex set of
every $2$-edge-coloured complete graph can be covered by two
monochromatic paths. The two paths may have different colours.
Gy\'arf\'as~\cite[Section~3.6]{Mem} recalls that when he first told
Erd\H{o}s about this result, Erd\H{o}s thought that the two paths
had to have the same colour. This led them to ask how many paths
are needed if all the paths must have the same colour.

Let $K_n$ be the complete graph on $n\ge1$ vertices. We use red
and blue for the two edge colours. A subgraph is \emph{monochromatic}
if all its edges have the same colour. A single vertex counts as a
path of either colour. We require the paths in a collection to be
all red or all blue unless we say otherwise. They may share
vertices and edges. A vertex is covered if it lies on at least one
of the paths, and we count it only once.

Erd\H{o}s and Gy\'arf\'as~\cite[Corollary~2]{EG} proved that at most
$2\sqrt n$ monochromatic paths, all of the same colour, suffice to
cover the entire vertex set of every $2$-edge-coloured $K_n$.
To see why many paths may be needed, partition the vertex set into
two sets $A$ and $B$. Colour all edges inside $A$ blue and all other
edges red. Every blue path meeting $B$ is a single vertex. Every
red path contains at most $|B|+1$ vertices of $A$, since no two of
them are consecutive on the path. Taking $|B|=\lfloor\sqrt n\rfloor-1$
shows that at least $\lfloor\sqrt n\rfloor$ paths may be needed,
as observed in~\cite{PVW}.

Erd\H{o}s and Gy\'arf\'as asked whether this last bound is best
possible (see also~\cite[Problem~3]{Gy95} and~\cite[Conjecture~9]{Gy}).

\begin{conjecture}[Erd\H{o}s and Gy\'arf\'as~{\cite[Problem~2]{EG}}]\label{sqrt}
In every $2$-edge-coloured complete graph on $n$ vertices, there
exists a collection of at most $\sqrt n$ monochromatic paths, all of
the same colour, which cover the entire vertex set.
\end{conjecture}

Pokrovskiy, Versteegen and Williams~\cite[Theorem~1.3]{PVW} proved
Conjecture~\ref{sqrt} for $n>20^{40}$. Chen and Chen~\cite[Theorem~1.5]{CC}
proved it for all $n$.

One can also fix the number of paths and ask how many vertices they
can cover. For one path, the answer is $\lfloor 2n/3\rfloor+1$ by
the path Ramsey theorem of Gerencs\'er and Gy\'arf\'as~\cite{GG}
(see Theorem~\ref{thm:GG}).
For every positive integer $k$, Erd\H{o}s and Gy\'arf\'as~\cite{EG}
proved that in every $2$-edge-coloured $K_n$ there exists a collection
of $k$ monochromatic paths, all of the same colour, which cover at
least $(k+1)n/(k+2)$ vertices.

The paths may need to share vertices. To see this, we adapt an
example of Erd\H{o}s and Gy\'arf\'as~\cite{EG}. Take $|A|=13$ and
$|B|=6$ in the colouring above. Two blue paths cover at most $14$
vertices, since each vertex of $B$ needs a path of its own. Two
red paths with no common vertex together contain at most six vertices of
$B$ and hence at most eight of $A$. Yet for $n=19$ and $k=2$ the
bound of Erd\H{o}s and Gy\'arf\'as requires at least $15$ vertices.

Two paths are \emph{edge-disjoint} if they have no common edge.
They may still share vertices. Erd\H{o}s and Gy\'arf\'as asked the
following question.

\begin{problem}[Erd\H{o}s and Gy\'arf\'as~{\cite[Problem~1]{EG}}]\label{edgeproblem}
Let $k$ be a positive integer. In every $2$-edge-coloured complete
graph on $n$ vertices, does there exist a collection of $k$ pairwise
edge-disjoint monochromatic paths, all of the same colour, which
cover at least $(k+1)n/(k+2)$ vertices?
\end{problem}

It suffices to find at most $k$ paths. We can always add single-vertex
paths of the chosen colour, repeating them if necessary, since they
use no edges.

We give a sharp answer to Problem~\ref{edgeproblem}. We state it in
terms of the number $h$ of vertices we may leave uncovered.

\begin{theorem}\label{main}
Let $n,k\ge1$ and $h\ge0$ be integers. If $n\le(k+2)(h+k)$, then
in every $2$-edge-coloured complete graph on $n$ vertices, there
exists a collection of at most $k$ pairwise edge-disjoint
monochromatic paths, all of the same colour, which cover at least
$n-h$ vertices. Given the matrix of edge colours, we can find
such paths in $O(n^2)$ time after reading $k$ and $h$.

If $n>(k+2)(h+k)$, there is a $2$-edge-colouring of $K_n$ in which
no collection of at most $k$ monochromatic paths, all of the same
colour, covers at least $n-h$ vertices, even if the paths may share
edges.
\end{theorem}

For the second part, suppose $n>(k+2)(h+k)$ and use the colouring
above with $|B|=h+k$.
To miss at most $h$ vertices, a collection of blue paths must cover
at least $k$ vertices of $B$. Each of these needs a path of its own.
Since $|A|=n-h-k>h$, we also need a path in $A$. On the other hand,
each red path contains at most $h+k+1$ vertices of $A$. Thus $k$
red paths together cover at most $h+k+k(h+k+1)=(k+2)(h+k)-h<n-h$
vertices.

The least nonnegative integer $h$ with $n\le(k+2)(h+k)$ is
$\max\{0,\lceil n/(k+2)\rceil-k\}$. Hence the largest number of
vertices that we can guarantee in Problem~\ref{edgeproblem} is
\[
 n-\max\left\{0,\left\lceil\frac{n}{k+2}\right\rceil-k\right\}
 =\min\left\{n,\left\lfloor\frac{(k+1)n}{k+2}\right\rfloor+k\right\}.
\]
This is at least $(k+1)n/(k+2)$ since $k\ge1$. For $k=1$ we recover
the path Ramsey bound. For $n=19$ and $k=2$ the sharp bound is $16$.
Two vertex-disjoint paths of the same colour cover at most $14$
vertices in the example above.

Taking $h=0$ gives the following strengthening of Conjecture~\ref{sqrt}.

\begin{corollary}\label{full}
In every $2$-edge-coloured complete graph on $n$ vertices, there
exists a collection of at most $\lfloor\sqrt n\rfloor$ pairwise
edge-disjoint monochromatic paths, all of the same colour, which
cover the entire vertex set. This bound is best possible.
\end{corollary}

\begin{proof}
By Theorem~\ref{main}, we need the least positive integer $k$ such
that $n\le k(k+2)$, or equivalently $n<(k+1)^2$. This integer is
$\lfloor\sqrt n\rfloor$.
\end{proof}

Eugster and Mousset~\cite[Corollary~3]{EM} studied covers by
monochromatic paths when only some of the available colours may
be used. For a $3$-edge-coloured $K_n$, the number of paths needed
in the worst case has order $n$ if all paths must have the same
colour and order $n^{1/3}$ if they may use two colours.

If the paths may have different colours and each vertex must lie on
exactly one path, we obtain the partition problem studied by Gy\'arf\'as.

\begin{conjecture}[Gy\'arf\'as~{\cite[Conjecture~1]{Gy89}}]\label{partition}
For every positive integer $r$, the vertices of every $r$-edge-coloured
complete graph can be partitioned into at most $r$ monochromatic paths.
\end{conjecture}

For $r=2$, the conjecture holds by Gerencs\'er and Gy\'arf\'as~\cite{GG} and
Gy\'arf\'as~\cite[Proposition~1]{Gy}.
Pokrovskiy~\cite[Theorem~1.5]{Pok} proved the case $r=3$.
Li and Wang~\cite[Theorem~1.2]{LiW} disproved the conjecture for all
sufficiently large $r$. For each $n\ge118$, Liu and
Wu~\cite[Theorem~1.4]{LiuW} gave a $4$-edge-colouring of $K_n$
in which every such partition needs at least five paths.

The distinction between the two colour requirements also arises
for cycles. In this paragraph we count a single vertex or a single
edge as a cycle. In a red--blue $K_n$, one can partition
the vertices into a red cycle and a blue cycle, allowing one of them
to be empty. \L{}uczak, R\"odl and Szemer\'edi~\cite{LRS} proved this
for sufficiently large $n$. Allen~\cite{Allen} reduced the threshold.
Bessy and Thomass\'e~\cite{BT} proved it for all $n$. If the cycles
must have the same colour but may intersect, Liu, Teodomiro and
Yang~\cite[Theorem~1.2]{LTY} showed that $\lceil\sqrt n\rceil$ cycles
suffice. This bound is attained whenever $n+1$ is a square.

We follow the induction of Erd\H{o}s and Gy\'arf\'as~\cite{EG}.
They find a set $S$ covered by both a red path and a blue path.
They delete $S$, apply induction and add the path of the colour
given by induction. Pokrovskiy, Versteegen and Williams~\cite{PVW}
combine this idea with a bipartite Ramsey theorem of Gy\'arf\'as and
Lehel~\cite{GL}.

For our proof, the key is to choose the two paths so that every
edge of either path has an end in $S$. We can then add either
path without using an edge of the graph left after deleting $S$.
If that graph is too large for induction, we try to cover the
required number of vertices by red paths. When this fails, the
ends of these paths tell us where to find enough blue edges to
construct a blue cover. To obtain the time bound, we keep part
of the red path for the next step of the induction.

\section{Joining paths and covering prescribed vertices}\label{sec:tools}

We write $V(G)$ for the vertex set of a graph $G$ and $xy$ for
the edge joining $x$ and $y$. If $xy$ is red,
we call $y$ a red neighbour of $x$, and similarly for blue. A path
$x_1\cdots x_t$ has distinct vertices $x_1,\ldots,x_t$ and edges
$x_ix_{i+1}$ for $1\le i<t$. Its ends are $x_1$ and $x_t$. A single
vertex, or \emph{singleton}, serves as both ends. A path
\emph{alternates} between disjoint sets $X$ and $Y$ if its vertices
lie in $X\cup Y$ and each edge joins $X$ to $Y$.

We use the diagonal case of the path Ramsey theorem
(see also~\cite[Corollary~1]{EG}).

\begin{theorem}[Gerencs\'er and Gy\'arf\'as~{\cite[Theorem~1]{GG}}]\label{thm:GG}
Every $2$-edge-coloured complete graph on $n$ vertices contains a
monochromatic path on at least $\lfloor 2n/3\rfloor+1$ vertices.
\end{theorem}

Gerencs\'er and Gy\'arf\'as use the following observation for a
longest red path. We use the same observation for any red path
that cannot be extended at an end or by insertion.

\begin{observation}[Gerencs\'er and Gy\'arf\'as~{\cite[proof of Theorem~1]{GG}}]\label{pair}
Let $P$ be a red path in a red--blue complete graph. Suppose that
we cannot extend $P$ in red by adding a vertex outside $P$ at either
end or by inserting it between two consecutive vertices of $P$.
Then every vertex outside $P$ is joined in blue to both ends of $P$
and to at least one vertex of each consecutive pair on $P$.
Moreover, given three distinct vertices outside $P$ and two
consecutive vertices on $P$, one of the latter two has at least
two blue neighbours among the three.
\end{observation}

Let $P=x_1\cdots x_t$ be a red path in $K_n$ satisfying the
hypotheses of Observation~\ref{pair}. Put $X=V(P)$,
$Y=V(K_n)\setminus X$ and $m=|Y|$. We first join blue paths in
$Y$ using vertices near the start of $P$.

\begin{lemma}\label{join}
Suppose $b\ge2$ and $t\ge2b-3$. We can join any $b$ vertex-disjoint
blue paths in $Y$ into a blue path with both ends in $Y$ by adding
$b-1$ vertices from $x_1,\ldots,x_{2b-3}$. We can choose these
vertices so that their indices, in increasing order, start at $1$
and differ successively by at most two.
\end{lemma}

\begin{proof}
Reserve $x_1$ for the last join and set $r=1$. While at least
three paths remain, choose one end from each of three distinct
paths. By Observation~\ref{pair}, one of $x_{r+1},x_{r+2}$ is
joined in blue to at least two of the chosen ends. Join the two
corresponding paths through this vertex and set $r$ to its index.

Each step increases $r$ by at most two. Before step $i$, where
$1\le i\le b-2$, we have $r+2\le1+2i\le2b-3$. Both candidates
therefore exist, and neither has been used. The paths remain
vertex-disjoint and their ends stay in $Y$. Join the last two
through $x_1$, which is blue to all of $Y$. For $b=2$ this is
the only step.
\end{proof}

If $P$ is long enough, we can also control which vertices of $X$
the blue path uses.

\begin{lemma}\label{long}
Suppose $m>0$ and $t\ge2m+1$. There is a blue path $Q$ alternating
between $X$ and $Y$ that covers $Y$ and exactly $m+1$ vertices
of $X$. Write $S=V(Q)\cap X$. We may impose either of the following
conditions, possibly with different choices of $Q$.
\begin{enumerate}
\item[(i)] For some $1\le j\le2m+1$, the initial segment $x_1\cdots x_j$
contains $S$ and every edge of this segment has an end in $S$.
\item[(ii)] $Q$ contains any one prescribed vertex of $X$ that has
a blue neighbour in $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $Y=\{y\}$, take $x_1yx_j$ in (i), where $j\in\{2,3\}$ is chosen
by Observation~\ref{pair}. For (ii), join the prescribed vertex
through $y$ to an end of $P$ distinct from that vertex.

Suppose $m\ge2$. Apply Lemma~\ref{join} to the $m$ singletons in
$Y$. The resulting path $R$ alternates between $X$ and $Y$.
Let $r\le2m-3$ be the largest index of a vertex of $P$ on $R$.

For (i), extend one end of $R$ to $x_i$ with $i\in\{r+1,r+2\}$
and the other to $x_j$ with $j\in\{i+1,i+2\}$. This is possible
by Observation~\ref{pair} since $r+4\le2m+1\le t$. The indices
of the $m+1$ vertices in $S$ start at $1$, end at $j$ and differ
successively by at most two. Thus no two consecutive vertices of
$x_1\cdots x_j$ lie outside $S$.

For (ii), close $R$ through $x_t$ to form a blue cycle $C$ covering
$Y$ and $m$ vertices of $X$. We choose a blue edge $yv$ with
$y\in Y$ and $v\in X\setminus V(C)$. If the prescribed vertex lies
outside $C$, take it as $v$ and choose a blue neighbour $y$ in $Y$.
If it lies on $C$, take any $y\in Y$ and choose $v$ from
$\{x_{r+1},x_{r+2}\}$ by Observation~\ref{pair}. Both candidates
lie outside $C$ since $r+2<t$. Replacing either edge of $C$ at $y$
by $yv$ gives a path containing every vertex of $C$ and $v$.
\end{proof}

We next cover a prescribed set $A$ by a blue path that alternates
between $A$ and a second set $B$.

\begin{lemma}\label{groups}
Let $A,B$ be disjoint sets in a red--blue complete graph, with
$A\ne\varnothing$ and $|B|=w$.
\begin{enumerate}
\item[(i)] Let $x\in A$ and let $c\ge1$ be an integer. Suppose
$|A|\le w-2c+2$, $x$ has at least $c+1$ blue neighbours in $B$,
and every other vertex of $A$ has at most $c$ red neighbours in $B$.
Then there is a blue path starting at $x$ and ending in $A$ that
alternates between $A$ and $B$ and covers $A$.
\item[(ii)] Let $w\ge2$ and $|A|=w+1$. Suppose each vertex of $A$
has at most one red neighbour in $B$ and each vertex of $B$ has at
least two blue neighbours in $A$. Then there is a blue path that
alternates between $A$ and $B$ and covers $A\cup B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), we use induction on $|A|$. If $A=\{x\}$, take the
singleton $x$. Otherwise choose any $y\in A\setminus\{x\}$.
Since $x$ has at least $c+1$ blue neighbours in $B$ and $y$ has
at most $c$ red neighbours there, they have a common blue neighbour
$v\in B$. If $|A|=2$, take $xvy$.

If $|A|\ge4$, then $w\ge2c+2$. Delete $x$ and $v$. The new
starting vertex $y$ has at least $w-1-c\ge c+1$ blue neighbours
in $B\setminus\{v\}$. The other remaining vertices of $A$ still
have at most $c$ red neighbours there. Since
$|A|-1\le(w-1)-2c+2$, induction gives a path starting at $y$.
Prepend $xv$ to this path.

It remains to consider $A=\{x,y,z\}$. Now $w\ge2c+1$, so $y$ and
$z$ have at least $w-2c\ge1$ common blue neighbours in $B$.
If one of them, say $b$, differs from $v$, take $xvybz$.
Otherwise $v$ is their only common blue neighbour. Their blue
neighbourhoods then cover $B$, since the union has size at least
$2(w-c)-1\ge w$. Choose a blue neighbour $a\ne v$ of $x$ in $B$.
Interchange $y$ and $z$ if necessary so that $ay$ is blue.
The path $xayvz$ suffices.

For (ii), the red neighbour sets in $A$ of distinct vertices of
$B$ are disjoint. Arrange $A$ in a circle so that each nonempty
set forms a consecutive block. For each $y\in B$ with such a block,
assign $y$ to the gap between the first two vertices clockwise
after its block. Both vertices are outside the block, since $y$
has at least two blue neighbours in $A$. Thus both are blue
neighbours of $y$. Distinct blocks have distinct last vertices
and hence distinct successors, so the assigned gaps are distinct.

Every remaining vertex of $B$ is blue to all of $A$. Assign these
vertices to distinct unused gaps. Insert each vertex of $B$ in its
assigned gap. Since $|A|=|B|+1$, exactly one gap is empty. Opening
the circle there gives the required path.
\end{proof}

\section{Proof of Theorem~\ref{main}}

We prove the first part of Theorem~\ref{main} by induction on $k$,
keeping $h$ fixed. Put $u=k+h$ and suppose $n\le(k+2)u$.
Take a path given by Theorem~\ref{thm:GG} and call its colour red.
Extend it in red at either end or by insertion until neither
operation is possible. Write $P=x_1\cdots x_t$ for the resulting
path and use $X,Y,m$ as in Section~\ref{sec:tools}.
Since $t>2n/3$ and $n=t+m$, we have $t\ge2m+1$ and $n\ge3m+1$.
If $k=1$, then $3m+1\le3(h+1)$, so $m\le h$ and $P$ suffices.
Assume $k\ge2$.

\subsection{The induction step}\label{sec:ind}

If $m<u$, take $P$ and $\max\{0,m-h\}\le k-1$ singletons in $Y$.
We may therefore assume $m\ge u$. Put $d=m-u$ and $s=(k+1)u-t$.
Then $s-d=(k+2)u-n\ge0$.

Suppose $s\ge k$. Take $Q$, $S$ and $j$ from Lemma~\ref{long}(i).
Both $Q$ and $x_1\cdots x_j$ cover $S$. Every edge of $Q$ has
an end in $S$ by alternation, and the lemma gives the same
property for $x_1\cdots x_j$.

Delete $S$. Since $|S|=m+1$, the remaining graph has
$t-1\le(k+1)u-k-1=(k+1)(u-1)$ vertices. As $u-1=(k-1)+h$,
induction gives at most $k-1$ edge-disjoint paths of the same
colour covering all but at most $h$ of these vertices. If they
are red, add $x_1\cdots x_j$. If they are blue, add $Q$. Either
choice works if all are singletons. The added path covers $S$
and shares no edge with the paths found by induction.

It remains to treat the range
\begin{equation}\label{range}
           0\le d\le s\le k-1,\qquad
           s+2d+1\le(k-1)u,
\end{equation}
where the last inequality is just $t\ge 2m+1$.

\subsection{Choosing the red paths}\label{sec:red}

Since $P$ covers $X$, it suffices to cover at least $m-h=k+d$
vertices of $Y$ with at most $k-1$ further red paths, keeping all
the paths edge-disjoint. We build the new paths one at a time.
Each alternates between $Y$ and $X$ and has both
ends in $Y$. After finishing a path we remove only its vertices
in $Y$. Thus the new paths are disjoint on $Y$. They share no
edge with one another or with $P$, since each of their edges
joins $X$ to $Y$.

Let $U$ be the set of vertices of $Y$ still available when we start
a path. If no vertex of $X$ has two red neighbours in $U$, take a
singleton in $U$ and mark its only vertex. Otherwise start with a
red path $y'xy$, where $x\in X$ and $y',y\in U$.

For the first path we give priority to one choice. Suppose that
two distinct vertices $x,z\in X$ each have at least three red
neighbours in $Y$ and share a red neighbour $y$. Choose such
$x,z,y$ and take any red neighbour $y'\ne y$ of $x$ in $Y$.
Then $y'xy$ can be extended at $y$ through $z$, since $z$ has a
red neighbour outside $\{y',y\}$ in $Y$. In all other cases we
may use any available red path $y'xy$.

For a path starting with $y'xy$, extend it at $y$ by two red
edges at a time. Append a vertex of $X$ and then a vertex of $U$,
both outside the current path. Continue from the new end until
no such extension is possible. Mark the end at which we stop.

If the completed paths cover at least $k+d$ vertices of $Y$, we
are done. Otherwise at least $h+1$ vertices of $Y$ remain, so we
can start another path if we have used fewer than $k-1$ paths.
Suppose we have chosen $k-1$ paths $R_1,\ldots,R_{k-1}$ and still
fall short.

Each $R_i$ contains one more vertex of $Y$ than of $X$. Together
they cover at most $k+d-1$ vertices of $Y$, without repetition.
Thus the total number of occurrences of vertices of $X$ on these
paths is at most $(k+d-1)-(k-1)=d$. We count a vertex once for
each path on which it occurs.

We choose $B\subseteq Y$ and $c\in\{1,2\}$ for use in
Lemma~\ref{groups}. Call a vertex of $X$ \emph{exceptional} if
it has more than $c$ red neighbours in $B$.

Suppose first that some $R_i$ is a singleton. Set $c=1$. Let $B$
consist of the $k-1$ marked ends, in order of construction, followed
by any $h+1$ unused vertices of $Y$. Thus $|B|=u$.

We claim that if $x\in X$ has $r$ red neighbours in $B$, then
at least $r-1$ of the paths $R_i$ contain $x$. We may assume $r\ge2$.
At most one unused vertex of $Y$ is a red neighbour of $x$, since
all unused vertices were available
when we took the first singleton. Thus each red neighbour of $x$
in $B$ except the last in the order is the marked end of some $R_i$.
A later red neighbour was still available when we finished $R_i$.
These two neighbours rule out a singleton at that step. If $x$
were outside $R_i$, we could have extended $R_i$ through $x$ to
the later neighbour. Hence $x$ lies on $R_i$. Distinct marked ends
give distinct paths, proving the claim.

Each exceptional vertex therefore occurs at least once, so there
are at most $d$ exceptions. Since some $R_i$ is a singleton, each
$x\in X$ occurs at most $k-2$ times. By the claim, it has at most
$k-1$ red neighbours in $B$ and hence at least $h+1$ blue neighbours
there.

For $u\ge3$, at most one vertex of $X$ has just one blue neighbour
in $B$. Indeed, such a vertex has $u-1$ red neighbours and must
occur at least $u-2$ times. If $u\ge4$, then $2(u-2)>u-1\ge d$.
If $u=3$, then~\eqref{range} gives $3d+1\le(k-1)u\le6$, so $d\le1$.

Now suppose that no $R_i$ is a singleton. Each of the $k-1$ paths
contains a vertex of $X$. Since there are at most $d$ occurrences
in total and $d\le s\le k-1$, each path contains exactly one vertex
of $X$ and $d=s=k-1$. By~\eqref{range}, $(k-1)(u-3)\ge1$, so
$u\ge4$. Set $c=2$ and $B=Y$.

No two exceptional vertices have a common red neighbour in $Y$.
Otherwise our choice at the start of $R_1$ would have forced an
extension, giving two vertices of $X$ on $R_1$. Thus there are
at most $\lfloor m/3\rfloor\le u-1=h+d$ exceptions, since
$m=u+k-1\le2u-1$. If an exception has at most two blue neighbours
in $Y$, it is the only exception. Any other exception would need at
least three red neighbours among those at most two vertices.

\subsection{Building the blue paths}\label{sec:blue}

We partition $t-h$ vertices of $X$ into $k$ groups. For each
group we build a blue path meeting $X$ precisely in that group
and alternating between $X$ and $Y$. The paths are then
edge-disjoint even if they share vertices of $Y$. We also make
sure that at least one path covers $Y$. When using
Lemma~\ref{groups}, we take the group as $A$ and put $w=|B|$.

Suppose first that $d=0$. Then each $R_i$ is a singleton,
$c=1$, $B=Y$ and there are no exceptions. Since $t-h=k(u+1)-s$,
split the first $t-h$ vertices of $P$ into $k-s$ consecutive groups
of size $u+1$ followed by $s$ consecutive groups of size $u$.
For a group of size $u$, use Lemma~\ref{groups}(i) with $c=1$.
If $u\ge3$, any starting vertex has at least $u-1\ge2$ blue
neighbours in $B$. If $u=2$, then $k=2$, $h=0$ and $s\le1$. The group of size two,
if present, ends at $x_t$. Start there, as $x_t$ is blue to all of $B$.

For a group of size $u+1$, use Lemma~\ref{groups}(ii). Indeed,
when $u\ge3$ the group contains two disjoint pairs of consecutive
vertices of $P$. When $u=2$ it contains an end of $P$ and a
disjoint consecutive pair. In both cases Observation~\ref{pair}
gives each $y\in B$ two blue neighbours in the group.
Since $k-s\ge1$, at least one path covers $Y$. Together the paths
cover $n-h$ vertices.

Now suppose $d>0$. Then $u\ge3$ by~\eqref{range}. We first take
a blue path $Q$ covering $Y$ and exactly $m+1$ vertices of $X$.
If $c=1$ and an exception has only one blue neighbour in $B$,
it is the only such exception. Since $B\subseteq Y$, we can include
it in $Q$ by Lemma~\ref{long}(ii). Otherwise use Lemma~\ref{long}(i).

The first group is $V(Q)\cap X$. Since $t-h=k(u+1)-s$ and $m=u+d$,
the remaining $k-1$ groups must have total size
\begin{equation}\label{sizes}
                 N=t-(m+1)-h=(k-1)(u+1)-s-d.
\end{equation}
Of the $N+h$ vertices of $X$ outside $Q$, set aside as many
exceptions as possible, up to $h$ in total. At least $N$ vertices
remain available. At most $d$ are exceptional, since there were
at most $h+d$ exceptions by Section~\ref{sec:red}.

Suppose an available exception $v$ has at most $c$ blue neighbours
in $B$. Our choice of $Q$ rules out $c=1$. Thus $c=2$ and $v$ is
the only exception. Since we did not set it aside, $h=0$. Now
$u=k\ge4$, $m=2k-1$ and $s=d=k-1$, so $N=(k-1)^2=1+k(k-2)$.
Take $\{v\}$ as one blue path and split the other available vertices
into $k-2$ groups of size $k$. For each group, Lemma~\ref{groups}(i)
applies with $c=2$ and $w=m$, since $k\le m-2$ and every vertex
in the group has at least $m-2\ge3$ blue neighbours in $B$.
Together with $Q$ these paths cover all vertices.

Henceforth every available exception has at least $c+1$ blue
neighbours in $B$. To choose the group sizes, start with $k-1$
sizes equal to $u+1$ and decrease them by one in cyclic order
for $s+d$ steps. By~\eqref{sizes} their sum is $N$. As
$s+d\le2(k-1)$, each size is $u-1$, $u$ or $u+1$. Exactly
$L=\max\{0,k-1-s-d\}$ groups have size $u+1$. This leaves
$\min\{k-1,s+d\}\ge d$ smaller groups. Assign each available
exception to a different smaller group.

If $L>0$, then $c=1$, since $c=2$ would give $s=d=k-1$.
We reserve two disjoint pairs of consecutive vertices of $P$
for each group of size $u+1$. Start with the pairs
$(x_1,x_2),(x_3,x_4),\ldots$ and discard every pair meeting $Q$
or containing any of the original exceptions. We lose at most
$m+1+d$ pairs, since $Q$ meets $X$ in $m+1$ vertices and there
were at most $d$ exceptions. As $k-1>s+d\ge2$, we have $u\ge k\ge4$.
Using $t=(k+1)u-s$, $m=u+d$, $L=k-1-s-d$ and $s\ge1$, we obtain
\[
         t-2(m+1+d)-4L=(k-1)(u-4)+3s-2\ge0.
\]
Thus $\lfloor t/2\rfloor-(m+1+d)\ge2L$. We can put two pairs in
each group of size $u+1$.

If $L=0$, no pairs are needed. Fill the remaining places with
distinct available vertices not yet assigned to a group. This is
possible since at least $N$ vertices were available. Each group of
size $u+1$ contains no exception, and its two pairs give each
$y\in B$ two blue neighbours by Observation~\ref{pair}. Hence
Lemma~\ref{groups}(ii) applies to each such group.

In a smaller group $A$, start at its exception if there is one and
otherwise at any vertex. If $c=1$, then $w=u\ge3$ and $|A|\le u$.
If $c=2$, then $w=m=u+k-1\ge5$ and $s=d=k-1$, so $|A|=u-1\le m-2$.
In either case $|A|\le w-2c+2$. The starting vertex has at least
$c+1$ blue neighbours in $B$. This holds by construction for each
available exception and follows from $w-c\ge c+1$ for every other
vertex. Thus Lemma~\ref{groups}(i) applies.

The groups are disjoint, so the paths share no edge. Together they
cover $Y$ and $(m+1)+N=t-h$ vertices of $X$, as required.

\subsection{Running time}\label{sec:time}

Let $n$ denote the original number of vertices. We use the same
matrix of edge colours throughout, keeping a list of the vertices
in each call. Matrix lookups and operations on vertex indices take
constant time. If $k\ge n$, take all $n$ singletons. If $h\ge n$,
one singleton suffices.

We first show how to find a path meeting the bound in
Theorem~\ref{thm:GG} and the hypotheses of Observation~\ref{pair}.
We use the following result.

\begin{lemma}[Gy\'arf\'as~{\cite[Proposition~1]{Gy83}}]\label{half}
Given the matrix of edge colours of a red--blue complete graph
on $p$ vertices, one can find in $O(p)$ time a path through all
vertices on which the edge colour changes at most once.
\end{lemma}

This gives a partition into a red path and a blue path. At a
change of colour, assign the common vertex to just one of the
two paths. If the whole path is monochromatic, allow the other
path to be empty.

Consider a call on $p$ vertices. It inherits a segment of a
monochromatic path from the preceding call. The segment may be
empty and is empty in the first call. Let $a$ be the number of
vertices outside it. If $p>3a$, the segment already has more than
$2p/3$ vertices. We simply extend it in its colour at either end
or by insertion until neither operation is possible.

Suppose $p\le3a$. Start with the two paths given by
Lemma~\ref{half}. Call the longer one red, breaking ties
arbitrarily. Keep the blue path in its original order. Extend the
red path at either end or by insertion until neither operation
is possible. Write $P=x_1\cdots x_t$ for the resulting path and
$Y$ for the set of $m=p-t$ vertices outside it. If $t>2m$, we
can use $P$.

Suppose $t\le2m$. The key is that $Y$ still lies on the original
blue path. If we added $f$ vertices to the red path, the original
red and blue paths had $t-f$ and $m+f$ vertices, respectively.
Hence $t-f\ge m+f$, so $t\ge2f+1$ since $m\ge1$. Removing those
$f$ vertices from the blue path leaves at most $f+1$ nonempty
paths partitioning $Y$. Put $b=\lceil t/2\rceil$. Since
$f+1\le b\le m$, we can delete edges to split these paths into
exactly $b$ nonempty blue paths.

For $b\ge2$, apply Lemma~\ref{join} to join the $b$ paths through
$b-1$ vertices among $x_1,\ldots,x_{2b-3}$. Both ends are in $Y$.
Attach $x_t$ at one end. If $t=2b$, also attach a blue neighbour
of the other end from $\{x_{t-2},x_{t-1}\}$. Both candidates are
unused, and Observation~\ref{pair} guarantees the choice.
For $b=1$, attach $x_1$ at one end of the blue path and, if $t=2$,
attach $x_2$ at the other.

This blue path covers $Y$. It uses $b$ vertices of $P$ if $t=2b-1$
and $b+1$ if $t=2b$. In either case it misses just $b-1$ vertices
and has at least $m+b\ge2b>2(b-1)$ vertices. Thus it already
covers more than $2p/3$ vertices. Extend it in blue until neither
operation is possible. This completes the search with at most one
change of colour after the starting path was chosen.

We now name the colour of the final path red and use $P,X,Y,t,m$
as in Section~\ref{sec:tools} for this path.

To bound the time, consider a stage of extensions in one colour
starting with $q$ outside vertices. List the gaps between consecutive
vertices and the positions at the two ends. Store each gap by its
two neighbours, using a marker for a missing neighbour. Test a gap
by scanning the outside vertices. Discard a failed gap, since the
outside set only shrinks during this stage. A success replaces
one gap by two and leaves all others unchanged. There are at most
$p+1+2q$ tests, each costing $O(q+1)$ time. Updating the lists
costs $O(p)$ time per success, and there are at most $q$ successes.
This gives $O(p(q+1))$ time per stage.

If $p>3a$, there is one stage with $q=a$. If $p\le3a$, there are
at most two stages, each with $q\le p$. The initial partition and
the splitting of the blue path take $O(p)$ time. There are at most
$p$ joins, each costing $O(p)$ time even if we copy both paths.
Thus the search takes $O(p(a+1))$ time in either case, since
$p^2\le3pa$ in the second case.

The final number $m$ of outside vertices is at most $a$. Indeed,
either we kept the inherited segment or $m<p/3\le a$. Finding
$Q$ by Lemma~\ref{long} takes at most $m$ joins and hence also
costs $O(p(a+1))$ time.

When we apply induction in Section~\ref{sec:ind}, save both
$x_1\cdots x_j$ and $Q$ with their actual colours. On return, add
the saved path of the colour returned by the recursive call.
Saving the paths, forming the next vertex list and restoring a
path take $O(p)$ time.

Since $S\subseteq\{x_1,\ldots,x_j\}$, the next call inherits
$x_{j+1}\cdots x_t$, empty if $j=t$. Of the $t-1$ remaining
vertices, exactly $(t-1)-(t-j)=j-1$ lie outside this segment.
Thus the value of $a+1$ in the next call is $j\le2m+1<2|S|$.
The first call has $a+1=n+1$. Each call makes at most one
recursive call, so the deleted sets $S$ are disjoint. At least
one vertex remains. Thus the sum of $a+1$ over all calls is at
most $n+1+2(n-1)\le3n$.
Since $p\le n$ in each call, the total time so far is $O(n^2)$.

Only the last call can reach Section~\ref{sec:red}. For each
$x\in X$, count its red neighbours among the unused vertices of
$Y$. To start $R_1$, check for each $y\in Y$ whether two of its
red neighbours have counts at least three. This takes $O(n^2)$
time in total. Update the counts whenever we use a vertex of $Y$.
Use a separate array to record which vertices of $X$ lie on the
current path. To extend at $y$, find a red neighbour in $X$ outside
the path with positive count, then one of its unused red neighbours
in $Y$. Reset the array after each path. Each start, extension or
failed search costs $O(n)$
time. Each success uses a new vertex of $Y$, and each path has at
most one failed extension. Thus this part takes $O(n^2)$ time.

Direct scans suffice to form the groups in Section~\ref{sec:blue}
in $O(n^2)$ time. For each group $A$, Lemma~\ref{groups} takes
$O(|A||B|)$ time. In (i), scan $B$ once per step and a constant
number of times for the last three vertices. In (ii), scan the
edges between $A$ and $B$ to form the blocks and then fill the
gaps in one pass. Since the groups are disjoint, their sizes sum
to at most $n$. This proves the $O(n^2)$ bound.
\hfill$\square$

\section*{Statement on the use of AI}
The proof of Theorem~\ref{main} was obtained by GPT~6.3.
The authors understand the main ideas and overall structure of the
proof and believe it to be correct. They are currently checking
the proof in detail and revising its exposition.

\small\raggedright

\end{document}